\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.35in,vmargin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[colorlinks=true,allcolors=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The domain-size cutoff for symmetric operations in finite clones},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Preprint, December 30, 2026},
  pdfkeywords={finite clones, symmetric operations, finite simple groups, fixed points, tolerances, cyclic terms, computational complexity}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\title{The domain-size cutoff for\\
  symmetric operations in finite clones}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For clones on \(d\geq2\) points, the shortest initial interval of
arities forcing symmetric operations of every positive arity ends
at the largest prime at most \(d\). Idempotent clones attain this
bound for every \(d\). We characterize the sets of arities that
force symmetry on a prescribed initial interval, finite or infinite.
The criterion is unchanged if each test permits a different operation
for each input multiset. One arity forces symmetry in every arity
precisely when it is divisible by every prime at most \(d\).
To a missing arity we associate a finite simple group. Among the
indices of its maximal subgroups, taken once per conjugacy class,
the least is at most the missing arity and the sum is at most \(d\).
A finite algebra lacks a symmetric term in some positive arity
exactly when a subquotient of its square has two automorphisms
with no common fixed point, one an involution. The square can be
necessary. Recognizing symmetry in every arity from operation
tables is coNP-complete even for a single commutative idempotent
binary operation.
\end{abstract}

\section{Introduction}

A \emph{clone} on a set \(D\) is a family of operations \(D^m\to D\),
\(m\geq1\), containing all projections and closed under substitution.
An operation \(s\) of arity \(m\) is \emph{symmetric} if
\[
  s(x_{\pi(1)},\ldots,x_{\pi(m)})=s(x_1,\ldots,x_m)
  \qquad (\pi\in\mathfrak S_m,\ x\in D^m).
\]
The value may depend on multiplicities. Boolean median, for instance,
distinguishes \((0,0,1)\) from \((0,1,1)\). Dependence only on the set
of entries is called \emph{total symmetry} in \cite[Definition~17]{BBSW}.

\begin{theorem}[Sharp cutoff]\label{thm:cutoff}
Let \(d\geq2\) and let \(p_d\) be the largest prime at most \(d\).
If a clone on \(d\) points contains a symmetric operation of each arity
from \(1\) to \(p_d\), it contains one of every positive arity.
For every \(d\geq2\) there is an idempotent clone on \(d\) points whose
first missing symmetric arity is \(p_d\).
\end{theorem}

On six points, testing through arity five suffices. Testing through
four can fail. An operation is \emph{idempotent}
if \(f(x,\ldots,x)=x\), and a clone is idempotent if all its members
are. On a singleton the projections already supply every arity.

Brady and Mui \cite[Conjecture~1 and Theorem~2]{BM} asked whether
arities through \(d\) suffice. In their terminology, must every
semi-round clone be round? They proved this for \(d\leq4\) and
established sharpness for prime \(d\) \cite[Proposition~5]{BM}.
For a finite idempotent algebra, Brady
\cite[Theorem~3.19.5 and Corollary~3.19.6]{B} characterized symmetry
in every arity by a common fixed point of the automorphism group
of each simple subquotient and obtained the bound \(d\).
Brady's argument uses bounded width. The reduction to idempotent
operations below extends the bound to arbitrary clones.
Theorem~\ref{thm:cutoff} sharpens it on composite domains.

Which tests suffice if we want symmetry only through arity \(r\)?
An obstruction on at most \(d\) points may first fail beyond \(r\).
We need one group whose smallest nontrivial transitive action has
degree at most \(r\) and whose nontrivial primitive actions, taken
up to isomorphism, together fit on \(d\) points.

For a nontrivial finite simple group \(G\), choose one maximal subgroup
\(M_i\) from each conjugacy class of maximal subgroups. Write
\(a_i=[G:M_i]\) and put
\[
 \mu(G)=\min_i a_i,\qquad
 w(G)=\sum_i a_i,\qquad
 S(G)=\Big\{\sum_i c_i a_i:c_i\in\mathbb Z_{\geq0}\Big\}.
\]
Equal indices from different classes contribute separately to \(w(G)\).
Write \([r]=\{1,\ldots,r\}\) for a positive integer \(r\), and
\([\infty]=\mathbb Z_{>0}\). A set \(J\) of positive integers
\emph{forces} \([r]\) on \(d\) points if every clone on \(d\) points
with a symmetric operation in each arity in \(J\) has one in each
arity in \([r]\).

\begin{theorem}[Arity tests]\label{thm:tests}
Let \(d\geq1\) and \(r\in\mathbb Z_{>0}\cup\{\infty\}\).
Then \(J\) forces \([r]\) on \(d\) points if and only if every
nontrivial finite simple group \(G\) with \(w(G)\leq d\) and
\(\mu(G)\leq r\) satisfies
\begin{equation}\label{eq:hit}
                         J\cap S(G)\ne\varnothing .
\end{equation}
The criterion is unchanged if the hypotheses in arities \(j\in J\)
are local. For each \(x\in D^j\) one may choose a separate operation
in the clone constant on all permutations of \(x\). The conclusion
still requires one operation per arity working on all inputs.

The possible first missing symmetric arities on \(d\) points are exactly
the numbers \(\mu(G)\) with \(w(G)\leq d\). All are attained by
idempotent clones.
\end{theorem}

For \(d=1\) or \(r=1\) there is no group to test. Otherwise \(C_2\)
already requires an even test arity. More generally, for \(C_p\) of
prime order, \(w(C_p)=\mu(C_p)=p\) and \(S(C_p)=p\mathbb Z_{\geq0}\).

For \(A_5\) the nontrivial primitive actions have degrees \(5,6,10\)
\cite[Appendix~A.1]{MS}. Thus \(\mu(A_5)=5\) but \(w(A_5)=21\).
The natural action has no common fixed point, yet a subgroup
generated by a five-cycle is transitive. To make every proper
subgroup fix a point while keeping the whole group without one,
we need at least \(21\) points. Indeed, a point fixed by a maximal
subgroup has that subgroup as its stabilizer, and nonconjugate
stabilizers require different orbits. The three coset actions
together attain the bound.

\begin{proof}[Proof of Theorem~\ref{thm:cutoff} from Theorem~\ref{thm:tests}]
A nonabelian simple group has at least two classes of maximal subgroups.
Otherwise the conjugates of one proper subgroup \(M\) would cover \(G\),
since every cyclic subgroup is proper. Their union has size at most
\(1+[G:M](|M|-1)<|G|\). Thus \(2\mu(G)\leq w(G)\). If \(w(G)\leq d\),
Bertrand's postulate gives a prime strictly between \(\mu(G)\) and
\(2\mu(G)\), so \(\mu(G)<p_d\). For \(C_p\) the same size constraint
gives \(p\leq p_d\). Every failure has a first omission, hence one
at or below \(p_d\) by Theorem~\ref{thm:tests}. Taking \(G=C_{p_d}\)
there gives equality even for an idempotent clone.
\end{proof}

The two bounds have different origins. If arity \(m\) is missing,
\(\mathfrak S_m\) acts without a fixed point on the free algebra
of term functions, as in Carvalho and Krokhin \cite[Theorem~2]{CK}.
For finite relational structures, Meyer and~Starke
\cite[Definition~4.5 and Lemma~4.6]{MS} use the disjoint union
\[
                        P(G)=\coprod_i G/M_i
\]
of the nontrivial primitive \(G\)-sets. If there is no symmetric
polymorphism of arity \(m\), they obtain a primitive positive
construction of the graphs of this action for a simple section \(G\) of \(\mathfrak S_m\)
\cite[Lemmas~4.8--4.9 and Theorem~4.10]{MS}. They also determine
the missing symmetric arities of the equivariant operations on
\(P(G)\) \cite[Lemma~A.4]{MS}.
Meyer \cite[Theorem~6.2 and Appendix~A]{M} characterizes implications
between individual group conditions over clones of unrestricted
domain size, including the natural and regular actions.

For the conclusion in every arity, the upper bound in
Theorem~\ref{thm:cutoff} can already be deduced from Brady's
criterion and the minimal actions of Meyer and~Starke.
Pass to the idempotent algebra on a retract as in
Section~\ref{sec:sharp}. If some arity is missing, Brady's criterion
provides a subquotient of this algebra on which the automorphism
group has no common fixed point. The subquotients of one copy
are closed under taking subalgebras and quotients. Among actions
on these subquotients without a common fixed point, minimize first
the size of the algebra and then the group order. The minimality
argument below gives a simple group
\(G\) and disjoint orbits \(G/M_i\). Thus \(w(G)\leq d\).
A symmetric term on the shortest orbit would give a fixed point,
so \(\mu(G)\) is missing. The preceding prime estimate applies.

For a finite target interval this deduction loses the connection
with \(m\). The free algebra retains \(\mathfrak S_m\) but can be
much larger than the domain.
After treating failure of binary symmetry separately, we minimize
over actions on subquotients of finite powers, allowing only
sections of \(\mathfrak S_m\). We show that the resulting algebra
is a subquotient of one copy. Its acting group therefore satisfies
\emph{both} \(\mu(G)\leq m\) and \(w(G)\leq d\).

The main step is to prove simplicity of the algebra. If a minimal
nonzero congruence has distinct translates, either their joins give
separating quotients or they yield commuting translations.
In the first case an invariant tolerance allows us to combine
coordinates independently in the product of the quotients.
In the second, a common prime divisor of the two group orders would
give a smaller obstruction on a congruence class, while coprimality
allows averaging. Excluding arbitrary intermediate tolerances then
makes each nonconstant coordinate of a minimal representation
determine the quotient map.

Passing to a retract preserves symmetric arities but can change
the subquotients. In Section~\ref{sec:square} we return to the
original signature and answer the power question of Carvalho and
Krokhin \cite[Section~6]{CK}. Two copies suffice even with an
involution, and one can fail. The key is a single evaluation of
a term table. An equivariant evaluation into a set without a
common fixed point yields a quotient with the same property.
When a commutative binary term exists and the unary group on the
retract is nontrivial, we find this evaluation by studying an affine
action. Without binary symmetry, the swap on a loopless subalgebra of
the square supplies the involution.

The square bound also gives short certificates for the failure
of the all-arity condition. Section~\ref{sec:complexity} proves
coNP-completeness for algebras given by operation tables. The
reduction encodes a clique as a subalgebra on which a translation
has no fixed point. The same construction works for cyclic terms.

\section{Term tables and fixed points}\label{sec:tables}

Permutations of the variables act on the algebra of term functions. A fixed
table solves the corresponding identities on every input at once.

Let \(A\) be an algebra on a finite nonempty set \(D\) of size \(d\).
We allow any number of basic operations, each of finite positive
arity. Terms are formed from variables by applying basic operations,
with unused variables permitted. Operations on powers act
coordinatewise. A subalgebra is a nonempty subset closed under the
operations, and a homomorphism commutes with each operation.

Let \(\mathcal C=\mathbf{HS}(A^{\mathrm{fin}})\) be the class of all
algebras \(B\) for which there is a surjective homomorphism
\[
                  h\colon P\to B,\qquad P\leq A^I,\quad I\text{ finite}.
\]
Here \(P\leq A^I\) means that \(P\) is a subalgebra. The class
\(\mathcal C\) is closed under subalgebras, by taking inverse images,
and under homomorphic images, by composing surjections. Every identity
of \(A\) holds throughout \(\mathcal C\), by coordinatewise evaluation,
restriction and surjectivity.

A \emph{section} of a finite group is a quotient of a subgroup, up to
isomorphism. Sections of sections are sections, by taking inverse
images under the quotient map. Let \(\mathcal G\) be a family of
finite groups closed under taking sections. An action on an algebra
will always be by automorphisms. A fixed point means a point fixed by
the entire group, and an action need not be faithful.

For a finite group \(H\), a \emph{regular \(H\)-term} has variables
indexed by \(H\). Its operation on \(A\) is invariant under all left
translations of the indices. A \emph{cyclic term} of arity \(m\)
is a regular \(C_m\)-term, with no idempotence requirement.
For an idempotent variety, \cite[Proposition~2.1]{BKM} tests cyclic
arity \(m\) by asking whether every automorphism \(\alpha\) of every
member with \(\alpha^m=1\) fixes a point. For regular actions, Kazda
and Kompatscher \cite[Lemmas~10 and~13]{KK} treat normal subgroups,
quotients and the passage from single tuples to finite sets of tuples.
We use the free-algebra argument of \cite[Theorem~2]{CK} to keep
track of a specified family of groups.

\begin{proposition}[Fixed-point criterion]\label{prop:criterion}
The following are equivalent.
\begin{enumerate}
\item \(A\) has a regular \(H\)-term for each \(H\in\mathcal G\).
\item Each action of \(H\in\mathcal G\) on \(B\in\mathcal C\)
      has a fixed point.
\end{enumerate}
For a positive integer \(r\) and the family of sections of \(\mathfrak S_r\),
these conditions are equivalent to the existence of symmetric terms
in arities \(1,\ldots,r\). For the family of all finite groups they
are equivalent to the existence of symmetric terms of all positive
arities.
\end{proposition}

\begin{proof}
Evaluate a regular \(H\)-term on \((hz)_{h\in H}\) for any \(z\in B\).
Acting by \(g\) replaces \(h\) by \(gh\), so the value is fixed even
when the entries repeat. Conversely let \(H\) act on a nonempty
finite index set \(I\). In \(A^{D^I}\) the subalgebra \(F_I\)
generated by the columns \(\pi_i(x)=x_i\) consists precisely of
term tables. Indeed, these tables contain the columns and are closed
under pointwise operations, and every term is built from the columns.
With \((gx)_i=x_{g^{-1}i}\) and \((gt)(x)=t(g^{-1}x)\), row permutations
commute with all pointwise operations and send \(\pi_i\) to \(\pi_{gi}\).
A fixed table thus gives one term invariant on \emph{all} inputs.
Taking \(I=H\) with its regular action proves the converse.
For symmetry take \(I=[m]\) with the natural action of
\(\mathfrak S_m\), which embeds in \(\mathfrak S_r\) when \(m\leq r\).

For the other direction, suppose we have symmetric terms through
\(r\), yet some section of \(\mathfrak S_r\) acts without a fixed
point on \(B\in\mathcal C\). Choose such a section \(H\) of least
order, so every proper subgroup fixes a point of \(B\).
Start with a surjection \(\phi\colon L\to H\), \(L\leq\mathfrak S_r\).
As long as a point stabilizer maps onto \(H\), restrict \(\phi\) to
that stabilizer acting on the remaining points. This process stops
with a nonempty set of points since \(H\ne1\). For the final map,
still denoted by \(\phi\), any remaining point \(i\) gives
\(U=\phi(L_i)<H\) with
\([H:U]=[L:L_i\ker\phi]\leq[L:L_i]\leq r\).
A point fixed by \(U\) has an \(H\)-orbit of size \(j\leq[H:U]\).
Applying a symmetric \(j\)-ary term to a listing of this orbit
gives a fixed point, a contradiction. With symmetric terms of
every arity we can use any orbit directly.
\end{proof}

For finite \(r\), a nontrivial finite simple group \(G\) is a section of
\(\mathfrak S_r\) exactly when \(\mu(G)\leq r\). The stabilizer
argument gives a proper subgroup of index at most \(r\), contained
in a maximal subgroup of no larger index. Conversely, the action
on cosets of a subgroup of index \(\mu(G)\) has a proper normal
kernel, hence is faithful. Adding fixed points gives degree \(r\).

This controls the index. To control the size of the algebra we use
\emph{tolerances}, reflexive symmetric binary relations closed under
the basic operations applied coordinatewise.

\begin{theorem}[Localization]\label{thm:loc}
Let \(\mathcal G\) be closed under sections and let \(A\) be a finite
idempotent algebra with a commutative binary
term \(b\). Suppose some \(G\in\mathcal G\) acts without a fixed point on
some \(B\in\mathcal C\). Choose such a pair minimizing first \(|B|\)
and then \(|G|\). Then \(G\) is simple, \(B\) has no tolerances other
than equality and \(B^2\), and \(B\in\mathbf{HS}(A)\).
The \(G\)-set \(B\) contains a copy of \(P(G)\).
\end{theorem}

Here \(\mathbf{HS}(A)\) denotes the homomorphic images of subalgebras
of \(A\) itself. We prove Theorem~\ref{thm:loc} in
Sections~\ref{sec:minimal}--\ref{sec:lifts}. In particular it gives
the following form of the bounded-arity assertion.

\begin{proposition}[Fixed points from bounded arities]\label{prop:fixed}
If a finite idempotent algebra on \(d\) points has symmetric terms
in all arities through \(d\), every finite group action on every
\(B\in\mathcal C\) has a fixed point.
\end{proposition}

\begin{proof}
The singleton case is immediate. Otherwise the binary term is available.
A smallest obstruction for all finite groups would have at most \(d\)
points by Theorem~\ref{thm:loc}. Averaging any orbit by the corresponding
symmetric term gives a fixed point.
\end{proof}

\section{A minimal action and its invariant tolerances}\label{sec:minimal}

Fix \(A,B,G\) as in Theorem~\ref{thm:loc}. We have \(|B|\geq2\).
Minimality compares all actions in question, with a smaller algebra
taking precedence over a smaller group. On \(B\) the action is
faithful, since its image is a section, and every proper subgroup
of \(G\) fixes a point by the choice of \(|G|\).

A relation on \(B\) is \emph{compatible} if it is closed under the
basic operations applied coordinatewise. A \emph{congruence} is a
compatible equivalence relation. Write \(\Delta\) for equality and
\(\nabla=B^2\). Invariance under \(G\) refers to the diagonal action
on tuples. We shall use two consequences of minimality.
\begin{enumerate}
\item[(i)] \(B\) has no proper nonempty \(G\)-invariant subalgebra.
Indeed, the restricted action would have a fixed point by minimality.
\item[(ii)] The only \(G\)-invariant congruences of \(B\) are \(\Delta\)
and \(\nabla\). For if \(\Delta\subsetneq\theta\subsetneq\nabla\)
were invariant, the induced action on the smaller algebra \(B/\theta\)
would have a fixed class. Each class is a subalgebra by idempotence,
so this class would contradict (i).
\end{enumerate}

It follows that \(G\) is simple. For a nontrivial proper normal
subgroup \(N\), its fixed set would be nonempty, \(G\)-invariant
and closed under every operation, hence all of \(B\) by (i). This
contradicts faithfulness. Also, for each maximal subgroup \(M_i\)
a point fixed by \(M_i\) has stabilizer exactly \(M_i\). Nonconjugate
stabilizers give disjoint orbits, providing the asserted copy of
\(P(G)\) in \(B\).

For a tolerance \(T\) and \(k\geq1\), the pairs joined by a \(T\)-path
of length at most \(k\) form a tolerance \(T^k\). Indeed, pad paths with
loops to length \(k\) and apply a basic operation at each step.
The same argument with an arbitrary common length shows that the
transitive closure of \(T\) is a congruence.

A proper power of a tolerance may give every pair a common neighbor.
The first longer list for which a common witness fails will yield
a relation of higher arity.

\Needspace{6\baselineskip}
\begin{lemma}[Invariant tolerances]\label{lem:invariant}
The only \(G\)-invariant tolerances on \(B\) are \(\Delta\) and
\(\nabla\).
\end{lemma}

\begin{proof}
Suppose \(\Delta\subsetneq T\subsetneq\nabla\) is an invariant
tolerance. Its transitive closure is invariant, hence full by (ii).
Choose the largest \(k\geq 1\) with \(T^k\ne\nabla\), which exists
by finiteness. Every two points have a common \(T^k\)-neighbor, since
\(T^{k+1}=\nabla\) and \(k+1\leq 2k\).

\smallskip
\noindent\emph{Increasing the arity.}
Consider compatible \(G\)-invariant relations \(R\subsetneq B^h\),
\(h\geq 2\), symmetric in their positions and containing every tuple
with a repeated entry. One example is \(T^k\). For each such \(R\)
the center
\[
  Z(R)=\{c\in B:(c,x_2,\ldots,x_h)\in R
                     \text{ for all }x_2,\ldots,x_h\in B\}
\]
is empty. Indeed, \(Z(R)\) is invariant and proper. To check closure,
append the same arbitrary tail to each input in \(Z(R)\). Compatibility
puts the output in \(R\) with that tail unchanged by idempotence.
Thus (i) excludes a nonempty center.

For \(n\geq h\) let \(S_n(R)\) consist of the lists
\((x_1,\ldots,x_n)\) for which a \emph{single} \(y\in B\) satisfies
\begin{equation}\label{eq:witness}
  (x_{i_1},\ldots,x_{i_{h-1}},y)\in R
       \qquad\text{whenever }1\leq i_1<\cdots<i_{h-1}\leq n.
\end{equation}
The relation is symmetric and invariant. Applying a basic operation
to the witnesses gives a witness for the output, proving compatibility.
For a tuple in \(R\), take \(y=x_1\). Omitting the first position
recovers the tuple up to order, and any other omission repeats \(x_1\).
Thus \(R\subseteq S_h(R)\). Some \(S_n(R)\) is proper, since a witness
for a list with \(h-1\) copies of every element would lie in \(Z(R)\).

If \(S_h(R)=B^h\), take the least \(n>h\) with \(S_n(R)\) proper.
For a list of length \(n\) with a repetition, deleting one of two
equal entries gives a shorter list with a witness. The same witness
works for the original list. A choice in \eqref{eq:witness} either
uses both copies, hence repeats an entry, or occurs up to order in
the shorter list.

For \(R=T^k\) the common-neighbor property gives \(S_2(R)=B^2\),
so this construction yields a relation of the required kind of arity
at least three. Every such relation omits a tuple of distinct entries,
so \(h\leq |B|\). Choose \(R\) maximizing first \(h\), then \(|R|\).
Maximality of \(h\) makes \(S_h(R)\) proper. Since \(R\subseteq S_h(R)\),
maximality of \(|R|\) gives
\begin{equation}\label{eq:maximal}
                         S_h(R)=R.
\end{equation}

\smallskip
\noindent\emph{Two replacements.}
By symmetry, \eqref{eq:maximal} says that for each tuple outside \(R\)
and each \(y\in B\), some replacement of a single entry by \(y\)
leaves the tuple outside \(R\). Write an excluded tuple as
\((a,c,e,\mathbf w)\), allowing the suffix \(\mathbf w\) to be empty.
Set \(u=b(a,c)\). Replacing any entry beyond the first two by \(u\)
gives a tuple in \(R\). Indeed, it is the coordinatewise \(b\) of the
two tuples obtained by putting \(a\) and \(c\) in that position,
respectively. Both have repetitions, and idempotence copies all other
entries. On exchanging \(a,c\) if necessary, we therefore have
\[
                        (u,c,e,\mathbf w)\notin R.
\]

Now put \(v=b(c,e)\). Each of the first three replacements by \(v\)
belongs to \(R\), as seen from the coordinatewise identities
\[
\begin{aligned}
  (v,c,e,\mathbf w)&=b\bigl((c,c,e,\mathbf w),(e,c,e,\mathbf w)\bigr),\\
  (u,v,e,\mathbf w)&=b\bigl((c,c,e,\mathbf w),(a,e,e,\mathbf w)\bigr),\\
  (u,c,v,\mathbf w)&=b\bigl((c,c,e,\mathbf w),(a,c,c,\mathbf w)\bigr).
\end{aligned}
\]
Every input tuple on the right has a repetition. For a replacement
in the suffix, combine the two tuples with \(c\) and \(e\) in that
position. These too have repetitions. Thus the same \(v\) works in
every position, contrary to \eqref{eq:maximal}.
\end{proof}

\section{Term equalities and simplicity}\label{sec:simplicity}

On the affine plane over \(\mathbb F_3\), the kernels of \(x\), \(y\)
and \(x-y\) meet pairwise in equality, yet any two have full join
(see the appendix). Thus one cannot always separate a congruence
from the join of the others. In this case we will obtain translations
from a propagation rule. For a congruence \(\alpha\) on \(X\), consider
the following implication for every term \(t\) in two blocks of
variables and all lists of the indicated lengths.
\begin{equation}\label{eq:term}
 \mathbf x\mathrel{\alpha}\mathbf y,\quad
 t(\mathbf p,\mathbf x)=t(\mathbf p,\mathbf y)
 \quad\Longrightarrow\quad
 t(\mathbf q,\mathbf x)=t(\mathbf q,\mathbf y).
\end{equation}
Only the second block is constrained, coordinatewise by \(\alpha\).
The first block can change freely. Parameters are allowed by keeping
the corresponding entries fixed. This is the term condition for
centralization of \(\alpha\) by the universal congruence.

\begin{lemma}[Translations]\label{lem:term}
Let \(X\) be finite and idempotent with a commutative binary term \(b\).
Suppose congruences \(\alpha_1,\ldots,\alpha_s\) have full join and
each satisfies \eqref{eq:term}. There is an abelian group \(T\) of
automorphisms acting regularly on \(X\), normalized by all automorphisms
permuting the family. It is generated by translations \(\tau_{xy}\)
for \(x\mathrel{\alpha_i}y\), each taking \(x\) to \(y\) and preserving
their \(\alpha_i\)-class.
\end{lemma}

\begin{proof}
Write \(L_z(u)=b(u,z)\). For \(x\mathrel{\alpha_i}y\), an equality
\(L_z(x)=L_z(y)\) propagates to \(z=x\) and \(z=y\), giving
\(x=b(x,y)=y\). Thus \(L_z\) is injective on each \(\alpha_i\)-class
and maps the class of \(z\) onto itself by compatibility and finiteness.

In fact \(L_z\) permutes \(X\). If \(x\mathrel{\alpha_j}y\), then
\(L_x\) permutes that class, so some \(v\) in it satisfies
\(L_v(x)=L_x(v)=y\). For every \(i\), compatibility and injectivity
give an injection \(L_v\colon[x]_{\alpha_i}\to[y]_{\alpha_i}\).
Reversing the step gives equal sizes. Since the join is
full, each \(\alpha_i\) has classes of uniform size. Consequently
\(L_z([x]_{\alpha_i})=[L_z(x)]_{\alpha_i}\) for every \(x,i\).
The nonempty image of \(L_z\) is a union of classes for each
\(\alpha_i\), hence for their full join. It is therefore \(X\).

For \(N=|X|!\) the same exponent works for every parameter \(v\),
so the following formula defines a single term.
\[
              m(u,v,w)=b(L_v^{N-1}(u),L_v^{N-1}(w)).
\]
Since \(L_v^{N-1}=L_v^{-1}\) and \(L_v(v)=v\), we have
\(m(u,v,v)=m(v,v,u)=u\).
For \(x\mathrel{\alpha_i}y\) put \(\tau_{xy}(u)=m(u,x,y)\).
Since \(\tau_{xy}=L_{L_x^{-1}(y)}\circ L_x^{-1}\), it is a permutation
taking \(x\) to \(y\), and as a polynomial
it maps their class onto itself.

Write \(\tau=\tau_{xy}\). If a term \(t(\mathbf r,z)\) with parameters
satisfies \(t(\mathbf p,x)=x\) and \(t(\mathbf p,y)=y\) at some list
\(\mathbf p\), then
\begin{equation}\label{eq:transport}
               \tau t(\mathbf r,x)=t(\mathbf r,y)
                    \qquad\text{for all }\mathbf r.
\end{equation}
Apply \eqref{eq:term} to
\(m(t(\mathbf r,z_1),z_2,z_3)\) with second lists \((x,x,y)\)
and \((y,y,y)\). At \(\mathbf r=\mathbf p\) both values are \(y\),
so they agree for every \(\mathbf r\). The two values there are
\(\tau t(\mathbf r,x)\) and \(t(\mathbf r,y)\), respectively.

For a basic \(j\)-ary operation \(f\), apply \eqref{eq:transport} to
\[
       f\bigl(m(r_1,x,z),\ldots,m(r_j,x,z)\bigr).
\]
At \(r_1=\cdots=r_j=x\) this is \(z\) by idempotence, so \(\tau\)
commutes with \(f\). Applying \eqref{eq:transport} instead to
\(m(m(r_1,x,z),r_2,r_3)\), again at the all-\(x\) list, gives
\[
                \tau m(u,v,w)=m(\tau u,v,w).
\]
Taking \(v,w\) related by any \(\alpha_i\) proves commutation with
\(\tau_{vw}\). The generators act transitively by the full join.
An element fixing one point fixes all its translates, so the action
is regular. Conjugation by an automorphism \(g\) permuting the
congruences sends \(\tau_{xy}\) to \(\tau_{gx,gy}\), as required.
\end{proof}

\begin{lemma}[Simplicity]\label{lem:simple}
The algebra \(B\) is simple. Its only congruences are \(\Delta\)
and \(\nabla\), even without the invariance assumption.
\end{lemma}

\begin{proof}
Choose a minimal congruence strictly above \(\Delta\) and list its
distinct \(G\)-translates as \(\alpha_1,\ldots,\alpha_s\). They are
all minimal above \(\Delta\), so \(\alpha_i\cap\alpha_j=\Delta\)
for \(i\ne j\). Their join is full by (ii). If \(s=1\), this proves
simplicity. Assume \(s\geq2\) and put \(\beta_i=\bigvee_{j\ne i}\alpha_j\).
A join consists of pairs connected by chains of steps in the indicated
congruences. This connectivity relation is compatible by changing one
argument at a time, and every upper bound contains it.

\smallskip
\noindent\emph{The dependent case.}
Suppose \(\alpha_i\subseteq\beta_i\) for one \(i\). Then
\(\beta_i=\nabla\) for all \(i\) by transitivity on the indices.
To verify \eqref{eq:term} for \(\alpha_i\), move from \(\mathbf p\)
to \(\mathbf q\) one entry at a time along chains in the other
congruences. At each list the two outputs are \(\alpha_i\)-related.
If they agree before an \(\alpha_j\)-step, both new outputs are
\(\alpha_j\)-related to the common predecessor, so they agree by
\(\alpha_i\cap\alpha_j=\Delta\).

Lemma~\ref{lem:term} now gives \(T\). Fix a generator \(\tau_{xy}\)
of order \(n\). It preserves a proper congruence class, itself a
smaller subalgebra by idempotence. If a prime \(p\) divided both
\(n\) and \(|G|\), regularity would make \(\tau_{xy}^{n/p}\) act
freely on that class. This gives a new action of \(C_p\), which
belongs to \(\mathcal G\) by Cauchy's theorem and section closure,
contrary to minimality of \(|B|\). Thus each generator has order
coprime to \(|G|\). The product of their cyclic groups maps onto
\(T\) by commutativity, so \(\gcd(|T|,|G|)=1\).

Identify \(B\) with the additive group \(T\) by choosing an origin \(0\).
Normalization gives \(g(t)=g(0)+\phi_g(t)\), with \(\phi_g\) the
automorphism of \(T\) induced by conjugation. Multiplication by \(|G|\)
is invertible on \(T\). Hence there is a unique \(u\) with
\[
                    |G|u=\sum_{g\in G}g(0).
\]
For \(h\in G\) we have
\(|G|h(u)=|G|h(0)+\phi_h(\sum_g g(0))=\sum_g(hg)(0)=|G|u\).
Thus \(h(u)=u\), a contradiction. It follows that
\(\alpha_i\nsubseteq\beta_i\) for every \(i\).

\smallskip
\noindent\emph{Filling the product.}
Each \(\beta_i\) is now proper. Their intersection is proper and
\(G\)-invariant, hence equals \(\Delta\) by (ii). Thus the homomorphism
\[
      \eta\colon B\longrightarrow\prod_{i=1}^s B/\beta_i,
      \qquad x\longmapsto ([x]_{\beta_i})_{i=1}^s
\]
is injective. Each coordinate map is onto, so the image is a subdirect
product. We show that it is the whole product.

In \(B^2\) the subalgebra generated by \(\bigcup_i\alpha_i\) is a
\(G\)-invariant tolerance. It contains the diagonal, and both coordinate
interchange and the diagonal \(G\)-action preserve the generating set
and commute with the operations. Since the tolerance contains a pair
off the diagonal, it is all of \(B^2\) by Lemma~\ref{lem:invariant}.
Consequently for any \(x,y\in B\) we may choose a single term \(t\) and
pairs \((u_\ell,v_\ell)\in\alpha_{i_\ell}\), \(1\leq\ell\leq n\), with
\[
             x=t(u_1,\ldots,u_n),\qquad y=t(v_1,\ldots,v_n).
\]
For \(J\subseteq\{1,\ldots,s\}\), use \(u_\ell\) in place \(\ell\)
if \(i_\ell\in J\), and \(v_\ell\) otherwise. Modulo \(\beta_i\)
the two choices agree whenever \(i_\ell\ne i\). The resulting value
therefore agrees with \(x\) modulo \(\beta_i\) for \(i\in J\) and
with \(y\) modulo \(\beta_i\) for \(i\notin J\). We can thus combine
two image tuples on any set of coordinates. Given a target tuple,
choose for each \(i\) an image tuple with the desired \(i\)-th entry.
Taking \(J=\{i\}\) successively inserts each such entry while preserving
all the others. This proves surjectivity.

To obtain a fixed point in this product, use the transitive action
of \(G\) on the indices given by
\(g\alpha_i=\alpha_{g(i)}\). Since \(g\beta_i=\beta_{g(i)}\), it carries
the \(i\)-th factor to the \(g(i)\)-th by
\[
                   [x]_{\beta_i}\longmapsto[gx]_{\beta_{g(i)}}.
\]
These maps define a product action for which \(\eta\) is equivariant.
Every factor is smaller than \(B\), since each \(\beta_i\) contains
some \(\alpha_j\) strictly above \(\Delta\). The stabilizer
\({G_1=\{g\in G:g(1)=1\}}\) belongs to \(\mathcal G\), so by minimality
of \(|B|\) it fixes a class \(c_1\in B/\beta_1\).
For \(g(1)=i\), put \(c_i=gc_1\). If also \(g'(1)=i\), then
\(g^{-1}g'\in G_1\), so this is well defined. For all \(h\in G\)
we have \(hc_i=c_{h(i)}\). The tuple \((c_i)_i\) is therefore fixed,
and its unique preimage under \(\eta\) is fixed in \(B\), a
contradiction.
\end{proof}

\section{Arbitrary tolerances}\label{sec:tolerances}

The images in \(B\) of the coordinate fibers need not be permuted by
\(G\). We must therefore exclude even tolerances moved by the action.
For comparison, the basic tolerance theorem
\cite[Theorem~B.5.3]{B} gives a unique minimal tolerance above the
lower congruence of a prime quotient of type other than~\(1\),
subject to closure under that congruence and containment in the
upper one. We give a direct argument here.

A \emph{unary polynomial} of \(B\) is a term in one variable with
elements of \(B\) as parameters. It preserves every tolerance by
reflexivity. Parameters serve only to study relations on \(B\).

\begin{lemma}[All tolerances]\label{lem:all}
The only tolerances on \(B\) are \(\Delta\) and \(\nabla\).
\end{lemma}

\begin{proof}
The intersection of all tolerances strictly above \(\Delta\) is a
\(G\)-invariant tolerance, since \(G\) permutes this family. By
Lemma~\ref{lem:invariant} it suffices to find an off-diagonal pair
common to all of them.

Among nonconstant unary polynomials choose \(p\) with image \(U=p(B)\)
of least size. The identity is a candidate, and \(|U|\geq 2\).
We first construct a unary polynomial retraction onto \(U\). Put
\[
   x\equiv y\quad\Longleftrightarrow\quad
   p(q(x))=p(q(y))\quad\text{for every unary polynomial }q.
\]
By composition every unary polynomial preserves this equivalence.
Changing one argument at a time with the others fixed as parameters
shows it is a congruence. It is proper (take \(q\) to be the identity),
hence equality by Lemma~\ref{lem:simple}.

Choose distinct \(a,a'\in U\) and \(q\) with \(p(q(a))\ne p(q(a'))\).
Then \(p\circ q\circ p\) is nonconstant with image in \(U\), so
\(p(q(U))=U\) by minimality. Thus \(p\circ q\) maps \(B\) into \(U\)
and permutes \(U\). Hence \(e=(p\circ q)^{|U|!}\) retracts \(B\) onto \(U\).

The set \(U\) need not be a subalgebra. Using the retraction, define
on \(U\)
\[
                        x\star y=e(b(x,y)).
\]
This operation is commutative and idempotent. For each \(c\in U\)
the section \(\lambda_c(x)=x\star c\) is constant or a permutation
of \(U\). Indeed, the map \(x\mapsto e(b(e(x),c))\) is a unary
polynomial on \(B\) with image \(\lambda_c(U)\), so any nonconstant
section is onto by minimality. A constant \(\lambda_c\) has value \(c\)
by idempotence. If \(\lambda_{c'}\) is also constant, then
\(c=c'\star c=c\star c'=c'\).

Let \(T\) be any tolerance strictly above \(\Delta\). Its transitive
closure is full by Lemma~\ref{lem:simple}. Applying \(e\) to a path
between two points of \(U\) gives a path inside \(U\) with the same
endpoints. Hence \(T\) restricted to \(U\) is connected, and this
restriction is preserved by \(\star\).

Suppose first that all sections are permutations. If \(x\,T\,y\,T\,z\)
in \(U\), then \(\lambda_y\) fixes \(y\) and maps its set of neighbors
in \(U\) into itself. By finiteness it permutes that set. Take
neighbors \(x',z'\) of \(y\) with \(\lambda_y(x')=x\) and
\(\lambda_y(z')=z\). Combining \((x',y)\) and \((y,z')\) by \(\star\)
gives \((x,z)\in T\). Thus the restriction is transitive, whence
\(U^2\subseteq T\) by connectedness.

If there is a constant section, say at \(c\), connectedness and
\(|U|\geq 2\) give a neighbor \(a\ne c\) of \(c\) in \(U\).
For every \(t\in U\) we have
\[
                         c=c\star t\mathrel{T}a\star t.
\]
As \(\lambda_a\) is a permutation, this gives \(\{c\}\times U\subseteq T\).

The neighbor \(a\) may depend on \(T\), but \(U\), \(\star\) and the
possible index \(c\) do not. Thus every such \(T\) contains a common
off-diagonal pair, in the second case \((c,u)\) for any fixed
\(u\in U\setminus\{c\}\). Their intersection is therefore \(\nabla\).
\end{proof}

\section{Lifting along one coordinate}\label{sec:lifts}

\begin{proof}[Proof of Theorem~\ref{thm:loc}]
It remains to descend from a power to one coordinate. For strictly
simple algebras a related argument uses the absence of proper
nonsingleton subalgebras \cite[Lemma~1.5.9]{B}. Here it is the
absence of intermediate tolerances that controls the fibers.
Write \(h\colon P\to B\) for a surjective homomorphism with
\(P\leq A^I\), \(I\) finite. By restriction, choose \(P\) minimal
under inclusion among subalgebras still mapping onto \(B\).
Since \(|B|\geq2\), at least one coordinate is nonconstant on \(P\).
Fix any such coordinate \(i\).

Write \(\pi_i(p)=p(i)\) and \(P_c=\{p\in P:p(i)=c\}\) for \(c\in\pi_i(P)\).
Each fiber \(P_c\) is proper since \(\pi_i\) is nonconstant, and closed
by idempotence. Thus \(h(P_c)\ne B\) by minimality of \(P\).
Pairwise lifts alone need not give simultaneous lifts, as the last
example in the appendix shows. To find the first failure, put for
\(k\geq2\)
\[
                  R_k=\bigcup_{c\in\pi_i(P)} h(P_c)^k.
\]
A tuple lies in \(R_k\) precisely when its entries have lifts in a
single fiber. Each \(R_k\) is symmetric and compatible. Since \(h\) is
a homomorphism, applying a basic \(j\)-ary operation \(f\) positionwise to lists of lifts in
\(P_{c_1},\ldots,P_{c_j}\) gives lifts of the output in \(P_{f(c_1,\ldots,c_j)}\).
Repeating a lift gives reflexivity of \(R_2\), so \(R_2\) is a tolerance.

No fiber maps onto \(B\), so a tuple listing \(B\) once lies outside
\(R_{|B|}\). Let \(k\geq 2\) be least with \(R_k\ne B^k\). We claim
\(k=2\), as is immediate if \(|B|=2\).

If \(k\geq 3\), then \(R_{k-1}=B^{k-1}\). Duplicating a lift shows
that \(R_k\) contains every tuple with a repetition. For arbitrary
\(a_1,\ldots,a_{k-2}\in B\) consider
\[
       T=\{(x,y)\in B^2:(a_1,\ldots,a_{k-2},x,y)\in R_k\}.
\]
Idempotence on the fixed positions gives compatibility. The relation
is symmetric, and repeated entries give both reflexivity and
\((a_1,y)\in T\) for every \(y\in B\). Thus \(T\) is a tolerance
containing an off-diagonal pair. Lemma~\ref{lem:all} gives \(T=\nabla\)
for every prefix, contradicting \(R_k\ne B^k\).

\Needspace{7\baselineskip}
Hence \(R_2\) is proper, so \(R_2=\Delta\) by Lemma~\ref{lem:all}.
Equivalently \(\ker\pi_i\subseteq\ker h\), giving
\[
  h=\bar h\circ\pi_i,\qquad
  \bar h\colon\pi_i(P)\to B,\qquad \bar h(p(i))=h(p).
\]
Since \(h\) and \(\pi_i\colon P\to\pi_i(P)\) are surjective
homomorphisms, so is \(\bar h\). Thus \(B\in\mathbf{HS}(A)\)
and \(|B|\leq|\pi_i(P)|\leq d\).
\end{proof}

The translation argument has a further consequence for cyclic terms.
Suppose \(A\) is idempotent on \(d\geq2\) points with a
commutative binary term and a cyclic term of each prime arity \(p\leq d\)
(invariance under one \(p\)-cycle suffices). Then no nonsingleton
\(X\in\mathcal C\) satisfies \eqref{eq:term} for the full congruence.
Indeed, otherwise Lemma~\ref{lem:term} gives a nonidentity generator
\(\tau\) on \(X\). Every self-map \(\ell\) of \(D\) satisfies
\(\ell^{d+d!}=\ell^d\) by its eventual cycles. Apply this identity
to the polynomial defining \(\tau\), reusing the same parameter
variables at each iterate. The resulting identity on \(A\) descends
to \(X\), where cancellation gives \(\tau^{d!}=1\).
Thus \(\tau\) has a power of prime order \(p\leq d\). It has no fixed
point by regularity, yet applying the cyclic term to a cyclically ordered
orbit gives one.

\section{Tests and first omissions}\label{sec:sharp}

\paragraph{Passing to idempotent operations.}
Localization applies to an idempotent algebra. Brady and Mui
\cite[Theorem~10]{BM} show that a minimal counterexample to their
conjecture on a smallest domain is idempotent. We need to preserve
the entire set of symmetric arities of a given clone \(K\) on \(D\).
Take a unary member of least image size. Its \(d!\)-th power \(e\) fixes its
image \(E\) pointwise, since all trajectories have reached cycles
whose lengths divide \(d!\). Minimality preserves the image size.
The operations
\[
                   f_E=(e\circ f)|_{E^j}\qquad(f\in K,\ \text{arity }j)
\]
form a clone on \(E\). Projections restrict to projections, and
substitution uses \(e\circ f\) as a lift of each inner operation.
All unary members are permutations, since a smaller image would lift
by precomposing with \(e\) to a smaller unary image on \(D\).
Normalize \(f_E\) by postcomposing with the inverse of its diagonal
\(x\mapsto f_E(x,\ldots,x)\), available as a power of that diagonal.
The idempotent members of the clone on \(E\) form a subclone.
Let \(A\) have precisely these members as basic operations.

If \(f\) has equal values on all orderings of a tuple in \(E^j\),
so does its normalized restriction. Conversely a term operation of
\(A\) has the form \(f_E\) and lifts to
\(e(f(e(x_1),\ldots,e(x_j)))\) in \(K\) with the same input
symmetries. Thus the two clones have the same global symmetric
arities, including when \(|E|=1\) and the lift supplies constants.

\paragraph{The obstruction on \(P(G)\).}
Write \(K_G\) for the clone of all operations on \(P(G)\) commuting
with the \(G\)-action. Its missing symmetric arities are precisely
the positive members of \(S(G)\) \cite[Lemma~A.4]{MS}. Indeed, a
\(G\)-invariant multiset has constant multiplicity on each orbit, so
its size lies in \(S(G)\), and every positive size in \(S(G)\) occurs.
A symmetric equivariant operation would have to send such a multiset
to a fixed point, which does not exist.

Conversely, in any other positive size each multiset has a proper
stabilizer. Every proper subgroup fixes a point of \(P(G)\), since
it lies in a conjugate of some \(M_i\). Choose one multiset from
each orbit and assign it a point fixed by its stabilizer. Extending
equivariantly is well defined and gives a symmetric operation. On a
constant multiset choose the repeated element, giving idempotence.

For any \(d\geq w(G)\) identify \(P(G)\) with a subset of \(D\).
Take all idempotent operations on \(D\) preserving that subset and
restricting there to members of \(K_G\). These conditions are
preserved by substitution. Restriction preserves symmetry, and
each idempotent symmetric \(j\)-ary witness extends to tuples
outside \(P(G)^j\) by taking the least input in a fixed order on
\(D\). Thus the symmetric arities are unchanged.

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
If \eqref{eq:hit} fails, the extended clone for that \(G\) passes
all tests in \(J\) but fails at \(\mu(G)\leq r\).

Conversely let \(K\) on \(d\) points miss a symmetric operation of
arity \(m\leq r\). We find a group as in the theorem for which
every positive member of \(S(G)\) fails even the local test.

If \(K\) misses arity two, then \(d,m\geq2\). Some \(u,v\in D\)
satisfy \(t(u,v)\ne t(v,u)\) for every binary \(t\in K\)
(compare \cite[Lemma~13]{KK}). Otherwise start with a projection
and equalize the values for one pair at a time by replacing
\(t(x,y)\) with \(s(t(x,y),t(y,x))\), choosing \(s\) to equalize
the current two values. Earlier equalities persist. A tuple with
equally many copies of \(u,v\) now witnesses local failure in
every even arity, by identifying variables within each block.
Thus \(G=C_2\) works.

Otherwise the idempotent algebra \(A\) on \(E\) has a commutative
binary term and still misses arity \(m\). Hence \(\mathfrak S_m\)
acts without a fixed point on \(F_{[m]}\). Apply
Theorem~\ref{thm:loc} within the sections of this particular
\(\mathfrak S_m\). The stabilizer argument bounds the least index
of the resulting simple section \(G\), while its disjoint primitive
orbits lie in a single \(B\in\mathbf{HS}(A)\). Thus
\[
             \mu(G)\leq m,\qquad w(G)\leq |B|\leq |E|\leq d .
\]
Fix \(j>0\) in \(S(G)\) and list an invariant multiset of size
\(j\) on the copy of \(P(G)\) in \(B\). Write
\(\pi\colon S\to B\) for a surjective homomorphism with \(S\leq A\).
Choose one lift \(a\in S^j\) of the list, before choosing any
operation. If \(f\in K\) passes the local test on \(a\), its
normalized restriction \(u\) satisfies \(u(a_\sigma)=u(a)\in S\)
for every reordering \(a_\sigma\). Hence the induced operation
satisfies \(u^B(\pi a_\sigma)=\pi u(a)\), where \(\pi\) acts on
tuples coordinatewise. Each \(g\pi a\) is such a reordering of
\(\pi a\). Equivariance of \(u^B\) would give
\(g\pi u(a)=u^B(g\pi a)=\pi u(a)\) for every \(g\in G\),
a contradiction.

The same tuple therefore witnesses failure for every candidate
operation. Neither an equivariant choice of lifts nor a subalgebra
on the primitive orbits was needed. In the \(A_5\) example we need only a list with constant
multiplicity on each of the three orbits. Thus if the local tests
succeed throughout \(J\), then \(J\cap S(G)=\varnothing\).
This proves sufficiency by contraposition, even for infinite \(J\).

If \(m\) was the first omission, \(\mu(G)\leq m\) and the omission
of \(\mu(G)\) imply equality. The extended clones above realize every
listed first omission.
\end{proof}

In particular \(4\) can never be first, since \(\mathfrak S_4\)
is solvable and its simple sections have prime order \(2\) or \(3\)
(compare \cite[Lemma~4]{CK}). Every \(n\geq5\) can be first on a
sufficiently large domain. The simple group \(A_n\) has
\(\mu(A_n)=n\) by its natural action and \(n!/2>(n-1)!\).
For any prescribed first omission \(n\), the least possible domain
size is \(\min_{\mu(G)=n}w(G)\), with empty minimum interpreted as
infinity. This is a finite search up to isomorphism since these groups
embed in \(\mathfrak S_n\). For example, \(P(A_6)\) shows that
testing the primes \(2,3,5\) need not force the interval through \(6\).

The first omission describes what can be inferred from consecutive
arities. A single arity can suffice if it has enough prime factors.

\begin{corollary}[One arity]\label{cor:one}
For \(d\geq1\), the singleton \(\{m\}\) forces all arities on \(d\)
points if and only if \(m\) is divisible by \(\prod_{p\leq d}p\), the
product over primes.
\end{corollary}

\begin{proof}
The groups \(C_p\) force divisibility by each prime \(p\leq d\),
which also suffices for those groups. For \(d=1\) the empty product
is one. Now let \(G\) be nonabelian simple with \(w(G)\leq d\).
Its indices \(a_i\) have gcd one. Indeed, a common prime divisor
would divide \(|G|\), but a Sylow subgroup for that prime lies
in a maximal subgroup of index prime to it.
Put \(a=\min_i a_i\) and \(b'=\max_i a_i\).
Modulo \(a\), nonnegative sums of the indices reach all residues,
since in a finite group inverses are positive powers. A shortest sum
in number of summands for each residue uses at most \(a-1\) summands,
as its partial sums, including zero, are distinct modulo \(a\).
Hence every integer at least \((a-1)b'\) belongs to \(S(G)\), by
adding copies of \(a\).

Since \(\mathfrak S_4\) is solvable, \(a\geq5\), so \(d\geq2a\geq10\).
The prime product is at least \(d^2\) for \(d\geq7\). Its values
are \(210\) for \(7\leq d\leq10\), \(2310\) for \(11\leq d\leq12\)
and \(30030\) for \(d=13\). For \(d\geq14\) put \(k=\lfloor d/2\rfloor\).
Bertrand's postulate supplies a new prime between \(k\) and \(2k\),
so induction gives a product at least \(k^2(k+1)>(2k+1)^2\).
Thus \(m\geq d^2>(a-1)b'\), verifying \eqref{eq:hit}.
\end{proof}

The same primitive actions test systems of identities in which
no operation is nested inside another. For comparison,
\cite[Theorem~4.22]{MS} relates failure of the condition for
\(G\) acting on \(P(G)\) to a primitive positive construction
for finite structures. Here we keep the domain size fixed.
By a \emph{linear identity} we mean one in which each side is
a variable or a single positive-arity operation symbol applied
to variables, with repetitions allowed. A clone satisfies a
system \(\Sigma\) if one interpretation of its symbols in the
clone satisfies the entire system.

\begin{corollary}[Linear identities]\label{cor:linear}
Let \(\mathcal G\) be closed under sections and contain \(C_2\).
On \(d\)-element sets, \(\Sigma\) forces a regular \(H\)-operation
for every \(H\in\mathcal G\) if and only if no \(K_G\) satisfies
\(\Sigma\) for a nontrivial simple \(G\in\mathcal G\) with \(w(G)\leq d\).
\end{corollary}

\begin{proof}
Suppose a clone satisfies \(\Sigma\) and fails the conclusion.
If it lacks a commutative binary operation, take as \(B\) its binary
tables, with all clone operations acting pointwise. The swap of inputs
gives an action of \(C_2\) without a fixed point and any orbit is a
copy of \(P(C_2)\). Here \(d\geq2\), and the chosen witnesses
to \(\Sigma\) act pointwise on the tables.

Otherwise pass to \(A\) as above. Setting every variable in an
identity equal shows that its two sides have identical diagonals
after restriction and postcomposition with \(e\). A variable side
has identity diagonal. Thus normalizing each symbol preserves
the identities simultaneously. The missing regular operation would
lift if present, so Proposition~\ref{prop:criterion} and
Theorem~\ref{thm:loc} give \(B,G\) as before.

In both cases \(B\) satisfies \(\Sigma\) by operations commuting with
\(G\), and contains \(P(G)\) as a \(G\)-set. There is an equivariant
retraction \(\rho\) onto this copy. On each remaining orbit choose
an image of a representative fixed by its proper stabilizer, then
extend equivariantly. Restricting the inputs to the copy and applying
\(\rho\) to the output preserves \(\Sigma\), since no operations
are nested and \(\rho\) fixes the copy. This gives witnesses in \(K_G\).

Conversely \(K_G\) has no regular \(G\)-operation, by evaluation on
\((gz)_{g\in G}\). To enlarge the domain while retaining \(\Sigma\),
choose a power of \(P(G)\) large enough to contain \(d\) points,
possible since \(|P(G)|\geq2\). Select \(d\) points including the
diagonal copy and retract the power onto them by any map fixing
them. Use the clone of all operations on the chosen points
preserving the diagonal copy and restricting there to \(K_G\).
Apply the witnesses coordinatewise and then retract. On diagonal
inputs their outputs are already diagonal. Thus these operations
belong to the clone and satisfy \(\Sigma\) by linearity. A regular
\(G\)-operation would restrict to one in \(K_G\), which is impossible.
\end{proof}

\section{Prime examples and decidability}\label{sec:finite}

For \(G=C_p\) the obstruction consists of the positive multiples
of \(p\). Brady and Mui \cite[Proposition~5]{BM} obtained the prime
lower bound using modular averages. For odd primes \(p\), Chen and
Larose \cite[Proposition~5.4]{CL} showed that the directed \(p\)-cycle
admits idempotent polymorphisms depending only on the set of entries
in every arity below \(p\), but no cyclic polymorphism of arity \(p\).
For multiset symmetry the affine example already gives the exact
divisibility criterion, as observed by Zhuk \cite[p.~47]{Z}.

\begin{proposition}[Affine realization of the prime lower bound]\label{prop:sharp}
For every prime \(p\) there is an idempotent clone on \(p\) points
having a symmetric operation of arity \(m\) exactly when \(p\nmid m\).
In particular the cutoff \(d\) cannot be lowered to \(d-1\) for
prime \(d\).
\end{proposition}

\begin{proof}
On \(\mathbb F_p=\mathbb Z/p\mathbb Z\) take all operations
\[
                 \sum_{i=1}^m a_i x_i,\qquad
                 \sum_{i=1}^m a_i=1,\qquad m\geq 1.
\]
The sum condition gives idempotence, allows all projections and is
preserved by substitution. Evaluation on the unit vectors recovers
the coefficients. Thus symmetry is equivalent to \(a_1=\cdots=a_m=a\),
and \(ma=1\) is solvable precisely when \(p\nmid m\).
\end{proof}

For \(p=3\) the single binary operation \(b(x,y)=-x-y\) already
exhibits the obstruction. It is symmetric and idempotent, and its
term clone lies in the clone of Proposition~\ref{prop:sharp}.
Its ternary terms realize the nine coefficient vectors of sum \(1\).
Up to permutation these are \((1,0,0)\), \((0,2,2)\) and \((2,1,1)\),
realized by \(x\), \(b(y,z)\) and \(b(x,b(y,z))\), respectively.
None is symmetric. Translation by \(1\) is an automorphism without a
fixed point, since \(b(x+1,y+1)=b(x,y)+1\).

\begin{corollary}[Finite test]\label{cor:test}
For a clone on a nonempty finite set with decidable membership of
operation tables, the existence of symmetric members in all positive
arities is decidable.
\end{corollary}

\begin{proof}
The unary projection supplies arity one, and a singleton needs no
test. For \(d\geq2\) and \(2\leq j\leq p_d\), a symmetric table is
determined by one value in \(D\) for each multiset of size \(j\)
over \(D\). There are finitely many assignments, and membership
is decidable for each. A table must exist in the clone for each
\(j\), and Theorem~\ref{thm:cutoff} makes this sufficient.
\end{proof}

For finite relational templates, decidability also follows from
the basic linear programming characterization
\cite[Theorem~1.6.18 and Corollary~3.17.13]{B}.
To apply Corollary~\ref{cor:test} directly, take the polymorphism
clone of a finite list of relations on \(D\). This clone
consists of all operations preserving those relations. Projections
preserve each relation and preservation is closed under substitution.
To test a \(j\)-ary table, apply it coordinatewise to each ordered
list of \(j\) tuples from each relation, allowing repetitions, and
check that the output belongs to that relation. The empty relation
is preserved vacuously. For a finite digraph the only relation
needed is its arc set.

\section{Automorphisms on subquotients of a square}\label{sec:square}

Carvalho and Krokhin \cite[Section~6]{CK} ask whether the algebra
witnessing failure can always be taken in \(\mathbf{HS}(A)\), or at
least in \(\mathbf{HS}(A^n)\) for bounded \(n\). These subquotients
must be taken in the original signature. Passing to the idempotent
operations on a retract need not preserve them.

\begin{theorem}[Square bound]\label{thm:square}
A finite algebra \(A\) lacks a symmetric term in some positive arity
if and only if a member of \(\mathbf{HS}(A^2)\) has two automorphisms
with no common fixed point, one of order two. The exponent two is
best possible even without the order condition.

If \(A\) is idempotent or has a commutative binary term, then without
the order condition one may use \(\mathbf{HS}(A)\).
\end{theorem}

The order condition in \cite[Theorem~2]{CK} is retained here.
Two-generation of finite simple groups gives the required pair
and later limits the search in the algorithm for initial intervals.
A different issue arises when the retract has nontrivial unary
operations. A single evaluation of a unary operation records a coset
of a point stabilizer. A normalizing element outside the stabilizer
moves every such coset by right multiplication. The odd order
theorem enters in finding that element.

\begin{lemma}[A stabilizer on the retract]\label{lem:normalizer}
Let a clone on a finite set \(E\) have a nontrivial permutation
group \(W\) as its unary part and contain a commutative idempotent
binary operation \(b\). For some \(a\in E\) the stabilizer \(W_a\)
is properly contained in its normalizer in \(W\).
\end{lemma}

\begin{proof}
If \(|W|\) were even, Cauchy's theorem would give an involution
\(s\). The unary operation \(x\mapsto b(x,sx)\) would identify a
pair interchanged by \(s\), contradicting injectivity. Thus \(W\)
has odd order and is solvable by the odd order theorem \cite{FT}.
In the last nontrivial term of its derived series choose a prime
\(p\) dividing the order of that term. The elements killed by \(p\)
in this abelian group form a nontrivial characteristic subgroup
\(N\), elementary abelian and normal in \(W\).

Choose \(a\) moved by \(N\) and identify \(V=Na\) with the vector
space \(N/N_a\) over \(\mathbb F_p\), with origin \(a\).
Since \(N\) is abelian, \(N_a\) fixes \(V\) pointwise, and
\(N/N_a\) acts regularly by translations. Normality makes \(V\)
a block for \(W\). Any element taking one point of \(V\) back into
\(V\) thus preserves \(V\) and conjugates translations to translations,
so acts affinely. In particular \(W_a\) induces a linear group on
\(V\). We do not assume that \(W\) preserves \(b\).

We claim that this linear image is a \(p\)-group. Otherwise by
Cauchy's theorem it contains an element \(k\) of prime order
\(q\ne p\). Put \(L=(k-1)V\ne0\). The sum \(1+k+\cdots+k^{q-1}\)
kills \(L\) and acts as \(q\) on the fixed space of \(k\).
Thus \(k-1\) is injective and hence invertible on \(L\).
We will show that \(b\) is the midpoint operation on \(L\).

For \(u,v\in L\) consider
\[
                       F(u,v)=b(u+v,u+kv).
\]
Write \(t_z\in N\) for a translation by \(z\) on \(V\) and choose
any lift \(\tilde k\in W_a\) of \(k\). For fixed \(u\) the unary
member \(x\mapsto b(t_u x,t_u\tilde k x)\) of \(W\) sends \(0\)
to \(u\). It therefore acts affinely on \(V\). For fixed \(v\)
the member \(x\mapsto b(t_v x,t_{kv}x)\) sends \(0\) to \(F(0,v)\),
already known to lie in \(V\), so it too acts affinely there.
Since \(F(u,0)=u\), subtracting the two axis restrictions gives
\[
               F(u,v)=u+Av+C(u,v)
\]
with \(A\colon L\to V\) linear and \(C\colon L\times L\to V\)
bilinear. Commutativity gives \(F(u,v)=F(u+(1+k)v,-v)\).
Subtracting this identity at \(u=0\) gives \(2C(u,v)=0\), so
\(C=0\) since \(p\) is odd. It follows that \(2Av=(1+k)v\).
For \(x,y\in L\) take \(v=(k-1)^{-1}(y-x)\) in \(L\) and \(u=x-v\).
Then \(b(x,y)=F(u,v)=(x+y)/2\). In particular \(L\) is closed
under \(b\).

On \(L\) we can now average any \(2^s\) powers of \(k\) by a balanced
binary term with operation \(b\). Take \(2^s\ge q(p-1)\) and choose
\(0\le c<p\) with \(qc\equiv 2^s\pmod p\). Use \(c\) copies of each
of \(1,k,\ldots,k^{q-1}\) and fill the remaining \(2^s-qc\)
places with the identity. This number is nonnegative and divisible
by \(p\). The sum of the maps vanishes on \(L\) by the preceding
norm calculation, and \(2^s\) is invertible. Lifting the powers to
\(W_a\) gives a unary operation constant on \(L\), contradicting
injectivity since \(|L|>1\). This proves the claim.

The induced \(p\)-group fixes a nonzero vector, since \(p\) does not
divide \(|V|-1\). Write this vector as \(wa\), \(w\in N\). Then
\(W_a\subseteq W_{wa}=wW_aw^{-1}\), so equality holds, and
\(w\notin W_a\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
If symmetric terms exist in every arity, apply one to a listing
of the entire subquotient. Both automorphisms permute the listing,
so its value is a common fixed point. Now suppose some arity is
missing. We first seek a pair on a subquotient of one copy when
the hypotheses of the last assertion hold. We impose no order
condition here and allow the identity as the second automorphism.

\smallskip
\noindent\emph{The idempotent case.}
If there is a commutative binary term, apply
Theorem~\ref{thm:loc} to all finite groups, using
Proposition~\ref{prop:criterion}. The resulting simple group is
generated by at most two elements, by the prime-order case and the
two-generation theorem (see, for instance, the stronger result in
\cite[Theorem~1.3]{KLS}).

Suppose there is no commutative binary term. By the equalization
argument in the proof of Theorem~\ref{thm:tests}, some \(u,v\)
satisfy \(t(u,v)\ne t(v,u)\) for every binary term \(t\).
The pairs \((t(u,v),t(v,u))\) form the subalgebra of \(A^2\)
generated by \((u,v),(v,u)\). This is the binary case of the
cyclic relation in \cite[Proposition~4.1.5 and Corollary~4.1.8]{B}.
It is nonempty, symmetric and loopless.

Choose a smallest subalgebra \(X\) of \(A\) carrying such a compatible
relation \(R\). The two projections coincide by symmetry, and their
common image is a subalgebra still carrying \(R\). Hence every vertex
of \(X\) has a neighbor.

If there is an odd closed walk in \(R\), choose a shortest one,
of length \(\ell\geq3\).
Let \(Q\) consist of pairs joined by an \(R\)-walk of length exactly
\(\ell-2\). It is loopless by minimality of \(\ell\), symmetric by
reversal and compatible by applying each operation step by step.
Splitting the walk into lengths \(1,1,\ell-2\) and padding the two
single edges by backtracking gives a triangle in \(Q\). The
\(Q\)-neighbors of a vertex of this triangle form a subalgebra by
idempotence. It is proper since the vertex is not its own neighbor.
The restriction of \(Q\) to this subalgebra contains the opposite
edge, contradicting minimality of \(X\).

Return to \(R\). Connectivity by even walks, including walks of
length zero, is a congruence. Indeed we can synchronize lengths by
backtracking, since there are no isolated vertices. Neighbors of
even-connected points are even-connected, and an edge inside one
class would give an odd closed walk. Thus each class has a unique
neighboring class distinct from itself. On the quotient \(R\)
therefore induces the graph of a fixed-point-free involution,
which is an automorphism by compatibility.

\smallskip
\noindent\emph{Factoring an observation through a quotient.}
Suppose a group acts on \(P\leq A^I\) and \(\rho\) is an equivariant
map from \(P\) to a set without a common fixed point. Suppose also
that \(\rho\) depends only on the coordinates in \(J\subseteq I\).
The equivalence \(\ker\rho\) need not be a congruence. Let \(\theta\)
be the join of all congruences of \(P\) contained in \(\ker\rho\).
Chains stay inside this equivalence, and equivariance permutes the
congruences in the join. Thus \(\theta\) is invariant and
\(\ker\pi_J\subseteq\theta\subseteq\ker\rho\), where \(\pi_J\)
is the coordinate projection. The map
\(\pi_J(x)\mapsto[x]_\theta\) is a well-defined surjective
homomorphism from \(\pi_J(P)\) to \(P/\theta\). A fixed class
would have a fixed \(\rho\)-value. We have therefore obtained an
action without a fixed point on a member of \(\mathbf{HS}(A^J)\),
even if the group does not preserve the chosen coordinates.

\smallskip
\noindent\emph{Returning to the original signature.}
Apply the reduction of Section~\ref{sec:sharp} to the term clone of
\(A\), writing \(e,D,E\) as there. Let \(W\) be the group of unary
members of the clone on \(E\), before normalization.

If \(W=1\), every restricted operation \(f_E\) is already idempotent.
The idempotent case supplies a subalgebra \(S\) of this algebra on
\(E\), a quotient \(\pi\colon S\to B\), and a group \(G\) generated
by at most two automorphisms of \(B\) without a common fixed point.
Choose representatives \(s_z\in S\) of \(z\in B\).
On the algebra \(F_B\) of \(B\)-indexed term tables of the original
\(A\), let \(G\) permute the variables as in Section~\ref{sec:tables}.
Put
\[
             \rho(t)=\pi\bigl(e(t((s_z)_{z\in B}))\bigr).
\]
Since \(t_E\) preserves \(S\) and descends through \(\pi\), the
observation equals \(t_E^B((z)_{z\in B})\). Permuting the variables
gives \(\rho(gt)=t_E^B((gz)_{z\in B})=g\rho(t)\), using the
automorphisms of \(B\) in the last equality. Thus the single row
\((s_z)_{z\in B}\) suffices, even if the action moves it.
The images of the generators on the resulting quotient in
\(\mathbf{HS}(A)\) still have no common fixed point.

Suppose \(W\ne1\) and \(A\) has a commutative binary term.
Its normalized restriction to \(E\) is commutative and idempotent.
Choose \(a\in E\) and \(w\in W\setminus W_a\) normalizing \(W_a\)
by Lemma~\ref{lem:normalizer}. Let \(P\leq A^E\) consist of the
restrictions to \(E\) of unary terms of \(A\), with values in
\(D\). Both \(w\) and \(w^{-1}\) lift to unary terms followed by
\(e\), carrying \(E\) into itself. Hence precomposition by \(w\)
permutes \(P\) and commutes with the pointwise operations.
For \(f\in P\) put
\[
                    \rho(f)=(ef)(a),\qquad ef=e\circ f\in W.
\]
Writing \(u=ef\), the value \(ua\) determines the left coset
\(uW_a\). Precomposition sends it to \(uwW_a\), well defined
because \(w\) normalizes \(W_a\). Equality of the two cosets would
give \(w\in W_a\). Thus \(\rho\) is equivariant for a cyclic action
with no fixed point on its image. Using only the coordinate \(a\)
gives a fixed-point-free automorphism in \(\mathbf{HS}(A)\).

\smallskip
\noindent\emph{Obtaining an involution.}
Whenever \(B\in\mathbf{HS}(A)\) has a pair \(g,h\) without a common
fixed point, use the swap and the map \((x,y)\mapsto(gx,hy)\) on
\(B^2\). Squaring a presenting surjection shows that
\(B^2\in\mathbf{HS}(A^2)\). A common fixed point would be diagonal
with its entry fixed by both \(g,h\). Since \(|B|>1\), the swap
has order exactly two.

It remains to handle arbitrary \(A\) without a commutative binary
term. The equalization argument above uses no idempotence. It gives
a nonempty symmetric loopless subalgebra of \(A^2\), on which the
swap is a fixed-point-free involution. Pair it with the identity.

\smallskip
\noindent\emph{Sharpness.}
On three points take all permutations as unary basic operations.
Every term is a permutation of a projection, so arity two is missing.
There is no proper subalgebra, and two-transitivity excludes intermediate
congruences. Every automorphism centralizes \(\mathfrak S_3\),
whose center is trivial, and the only proper quotient is a
singleton. Hence no member of \(\mathbf{HS}(A)\) works.
On the off-diagonal subalgebra of \(A^2\) the coordinate swap has
no fixed point.
\end{proof}

The involution can require a second copy even for idempotent
algebras with a commutative binary term. On \(\mathbb Z/3\mathbb Z\)
take the commutative operation \(b(x,x)=x,\ b(x,x+1)=x+1\).
Translation by one cycles the three distinct entries and fixes no
possible output, ruling out ternary symmetry. The automorphisms
are the rotations of the directed triangle. Identifying \(x\) with
\(x+1\) also identifies \(x\) with \(x+2\), by multiplying both by
\(x+2\). Every two-element subalgebra is a two-element semilattice
with trivial automorphism group. Thus there is no involution in any
of these subquotients.

\section{Recognition from operation tables}\label{sec:complexity}

The square bound gives a short certificate for failure of symmetry
in some arity. Here the input lists the elements of a finite algebra
and the full tables of finitely many basic operations. We ask about
its \emph{terms}, as in Brady's decision problem
\cite[Problem~3.17.1]{B}. For relational input, Chen and Larose
\cite[Corollary~6.10]{CL} prove NP-hardness of deciding whether
there are \emph{polymorphisms} invariant under input permutations
in every arity. They treat dependence only on the set of entries
as a separate condition.

\Needspace{14\baselineskip}
\begingroup\samepage
\begin{theorem}[Recognition]\label{thm:recognition}
Deciding whether a finite algebra has symmetric terms in all positive
arities is coNP-complete under polynomial-time many-one reductions.
The same holds for cyclic terms in all positive arities. Both problems
remain coNP-complete for a single commutative idempotent binary
operation. On this restricted class the following two problems
with input \((A,m)\) are also coNP-complete.
\begin{enumerate}
\item Does \(A\) have a cyclic term of arity \(m\)?
\item Does \(A\) have symmetric terms of every arity through \(m\)?
\end{enumerate}
Here \(m\) is a positive integer in binary. Hardness holds even
when \(m\) is a prime supplied in unary.
\end{theorem}
\endgroup
\begin{proof}
\emph{Certificates.}
By Theorem~\ref{thm:square}, failure for symmetric terms has a
certificate consisting of a subalgebra of \(A^2\), a congruence on it
and two automorphisms of the quotient with no common fixed point.
No order check is needed for soundness, by evaluation on the
whole quotient. For failure of cyclic terms in some arity, a
single fixed-point-free automorphism of a subquotient of the square
suffices (compare \cite[Proposition~1]{CK} for a witness in the
variety). To see necessity, the reduction in Section~\ref{sec:sharp}
preserves cyclic symmetry. With binary symmetry, on the idempotent
retract apply Proposition~\ref{prop:criterion} and
Theorem~\ref{thm:loc} to all cyclic groups. The resulting group
is cyclic of prime order. When \(W=1\), the single evaluation in
the proof of Theorem~\ref{thm:square} transports this cyclic
action. When \(W\ne1\), the coset argument already supplies one
fixed-point-free automorphism. If \(B=S/\theta\) with \(S\le A\), transport \(\theta\) to the
diagonal copy of \(S\) in \(A^2\); its quotient is isomorphic to \(B\)
and carries the same automorphism. Without binary symmetry we use the swap.
Conversely, list any orbit in cyclic order, repeating it to the
order of the automorphism. A cyclic term of this arity would give
a fixed point.

For the two problems with \(m\) as input we may more generally take
any idempotent algebra with a commutative binary term. For the cyclic
problem use the sections of \(C_m\). A regular \(C_m\)-term gives
terms for all divisors by repeating a block. Thus failure is equivalent
to a fixed-point-free automorphism of prime order dividing \(m\)
on a member of \(\mathbf{HS}(A)\), by Proposition~\ref{prop:criterion}
and Theorem~\ref{thm:loc}. A certificate need only exhibit a
fixed-point-free automorphism whose order divides \(m\).
Repeating any orbit to length \(m\) proves soundness, and no
factorization of \(m\) is needed.

For the initial interval use the sections of \(\mathfrak S_m\).
Failure gives a member \(B\) of \(\mathbf{HS}(A)\) and automorphisms
without a common fixed point preserving a nonempty subset of size
at most \(m\), namely an orbit of size \(\mu(G)\) in \(P(G)\).
For each \(z\in B\) choose an element of \(G\) moving \(z\).
This gives at most \(|B|\) automorphisms preserving the same
subset. A symmetric term of the size of that subset would give
a common fixed point somewhere in \(B\). No closure of the
subset under the operations is needed.

The singleton case is immediate. Otherwise the square has \(d^2\)
points and each certificate has polynomial size. For a basic
operation of arity \(j\), even testing compatibility on pairs
of input lists in the square takes at most \(d^{4j}\) such pairs,
the fourth power of the number of table entries. Closure and
preservation by the proposed permutations require at most
\(d^{2j}\) lists each. Equivalence, bijectivity, fixed points and
invariance of a listed subset can be checked directly. To test that
an order divides \(m\), check that each cycle length divides \(m\).

\smallskip
\noindent\emph{The reduction.}
We reduce the complement of the NP-complete clique problem
\cite[Main Theorem, item~3]{K}. The product will admit a translation
on a subalgebra over a full clique. In the absence of a full clique,
every subquotient must have a common fixed point for its automorphisms.

Let the input be a simple graph on \(V\) and an integer \(k\).
After deciding trivial cases we may assume \(2\leq k\leq |V|\).
For the least prime \(p>k\), Bertrand's postulate gives \(p<2k\),
so trial division suffices. Take \(k\) disjoint copies of \(V\)
as color classes. Between distinct classes put an edge exactly
when the original vertices are adjacent. Add \(p-k\) universal
singleton classes, joined to every vertex of every other class.
A clique meeting every class chooses distinct pairwise adjacent
original vertices in the first \(k\) classes, and any \(k\)-clique
extends to such a choice. Label the classes by \(\mathbb F_p\)
and write \(c(x)\) for the color of vertex \(x\).

Encode each nonzero difference \(\delta\) by a distinct binary
word \(v_\delta\) of length \(n=\max(3,\lceil\log_2 p\rceil)\),
with \(v_{-\delta}\) complementary to \(v_\delta\). Since \(p\)
is odd, the \((p-1)/2\) opposite pairs fit among the \(2^{n-1}\)
complementary pairs. One level of a chain will record one bit.

Take elements \(x_i\) for every vertex \(x\) and \(0\leq i<n\),
and a separate absorbing zero. Over one vertex put
\(x_i x_j=x_{\min(i,j)}\). The product over distinct nonadjacent
vertices is zero. Over an edge \(xy\) choose a winner and return
the element over that vertex one level above its own level,
taking successors modulo \(n\).
\begin{itemize}
\item At unequal levels the lower level wins, except that \(n-1\)
      beats \(0\).
\item At equal level \(i\), vertex \(x\) wins if bit \(i\) of
      \(v_{c(y)-c(x)}\) is one, and \(y\) wins otherwise.
\end{itemize}
Complementarity makes this a well-defined commutative idempotent
product. Its full table can be written in polynomial time.

\smallskip
\noindent\emph{Two adjacent vertices.}
Any pair over distinct adjacent vertices \(x,y\) generates both full
chains. From unequal levels, advance the lower one to the higher
one, or advance \(n-1\) to \(0\) in the exceptional pair. From equal
levels, multiply to advance the winner, then multiply the result by
the loser to advance the loser as well. Here \(n\geq3\) ensures
that each level beats its successor.

The algebra on these two chains is simple. To see this, write
\(\sim\) for a congruence. A cross identification \(x_i\sim y_j\)
with \(j>0\), multiplied by \(x_{j-1}\), gives
\(x_{\min(i,j-1)}\sim x_j\), hence \(x_{j-1}\sim x_j\) by the
chain minimum. Interchange the vertices if just \(i>0\).
If \(i=j=0\), multiply by the winner at level zero to identify its
first two levels. Thus any nontrivial congruence identifies adjacent
levels on some chain, since classes within a chain are intervals.

Suppose \(x_{i-1}\sim x_i\), \(1\leq i<n\). Multiply by \(y_i\).
The left product is \(x_i\). For \(i<n-1\) the right product is
\(x_{i+1}\) or \(y_{i+1}\). In the latter case the cross
identification just proved gives \(x_i\sim x_{i+1}\) as well.
We may therefore advance to the top level.

At \(i=n-1\) a win for \(x\) gives \(x_{n-1}\sim x_0\).
If \(y\) wins, then \(x_{n-1}\sim y_0\). Interchanging the roles
in the cross identification gives \(y_{n-2}\sim y_{n-1}\).
Multiplying by \(x_{n-1}\) gives \(y_{n-1}\sim y_0\), since
\(y_{n-2}x_{n-1}=y_{n-1}\) and the winning tie gives
\(y_{n-1}x_{n-1}=y_0\). Convexity thus collapses one chain.
Call it the \(x\)-chain. With subscripts modulo \(n\),
\(x_{j-1}y_j=x_j\) and \(x_{j+1}y_j=y_{j+1}\), including at
\(j=0,n-1\). Hence \(x_j\sim y_{j+1}\) for every \(j\), and the
two chains collapse together.

\smallskip
\noindent\emph{Detecting a clique.}
Every quotient of a subalgebra containing zero has an absorbing
element, necessarily unique and fixed by all automorphisms. Within
one chain each quotient is a chain with minimum and has trivial
automorphism group. In any remaining subalgebra the vertices
present form a clique, since a nonedge would produce zero. There
are at least two vertices, so generation supplies every level over
each of them. Any nontrivial identification collapses two chains
by the preceding calculation. Pairing a collapsed chain with each
remaining chain proves simplicity.

In such a clique algebra two elements are over the same vertex
exactly when they generate at most two elements. Automorphisms
therefore permute the chains, preserving levels by the minimum
operation. The equal-level products recover every bit of every
ordered color difference. There is at most one vertex of each
color. Fixing a base color \(c_0\), the induced permutation \(\sigma\)
therefore satisfies \(\sigma(c)-\sigma(c_0)=c-c_0\) throughout
the set of colors present. It is a translation. A nonzero translation
is transitive on \(\mathbb F_p\), so no proper nonempty subset admits
one. With every color present, translation by one preserves both
product rules and is a fixed-point-free automorphism of order \(p\).

On a full clique, a cyclic \(p\)-ary term evaluated on one orbit
of this translation would give a fixed point. Thus both cyclic
and symmetric terms fail in arity \(p\). If there is no full clique,
every member of \(\mathbf{HS}(A)\) has a common fixed point for
its automorphisms. By idempotence the last assertion of
Theorem~\ref{thm:square} gives symmetric terms of every arity,
hence cyclic terms as well. Taking \(m=p\) in the two questions
with an arity input, we obtain four positive answers exactly when
the input graph has no \(k\)-clique. This proves coNP-hardness
even when \(p\) is written in unary.
\end{proof}

\paragraph{Testing a fixed interval.}
For fixed \(m\), the initial interval through \(m\) can be tested
in polynomial time on arbitrary operation tables. Indeed, take
\(J=[m]\) in Theorem~\ref{thm:tests}. The global implication is
automatic, so the theorem permits separate tests on each tuple
in each arity \(j\leq m\). For a given tuple, form the matrix
whose rows are its \(j!\) permutations, retaining repetitions.
The columns generate precisely the term evaluations on these rows
in \(A^{j!}\). The test asks whether they generate a constant vector.
For a basic operation of arity \(\ell\), a pass uses at most
\((d^\ell)^{j!}\) lists. At most \(d^{j!}\) passes add vectors,
followed by one unchanged pass. There are at most \(d^j\) tuples.

For the single target arity \(m>2\), the situation is different.
By Kazda and Kompatscher \cite[Theorem~17]{KK}, for every
\(k\geq1\) there is a finite idempotent algebra in which any \(k\) input tuples
admit one term symmetric on each of them, yet no term is symmetric
on the whole domain. Their theorem
applies because the natural action of \(\mathfrak S_m\) has no
common fixed point and an \((m-1)\)-cycle fixes just one point.
Here \(k\) counts the input tuples before reordering. These examples
use several \(m\)-ary operations. With a commutative binary term,
for instance, the single-tuple tests at arity three already give
the interval through three. The complexity question for a single
fixed arity is posed separately in \cite[Question~20]{KK}.

\begin{corollary}[Testing an initial interval]\label{cor:time}
On idempotent algebras given by full operation tables, symmetry
through \(m\) can be decided in time
\[
               d^{O(\min(m,d))}\operatorname{poly}(N),
\]
where \(N\) is the total input length, including \(m\) in binary.
\end{corollary}

\begin{proof}
If \(d=1\) or \(m=1\), accept. Otherwise test binary symmetry
by the two-row test, rejecting if it fails. If the interval
still fails, localization in the proof of Theorem~\ref{thm:tests}
gives a subquotient \(B\) of one copy, a simple group acting on
\(B\) without a fixed point and an orbit of size
\(t\leq\min(m,d)\). Take two generators of this group, using
\cite[Theorem~1.3]{KLS} in the nonabelian case and allowing the
identity in the cyclic case.

The two orbit permutations need only induce automorphisms on a
common quotient. For each \(1\leq t\leq\min(m,d)\), enumerate
lists \(a_1,\ldots,a_t\) in \(A\), allowing repetitions, and pairs
of permutations of \([t]\). Let \(S\) be the subalgebra generated
by the list. For each of the two permutations
\(\sigma\) generate the subalgebra \(R_\sigma\le S^2\) from
\((a_i,a_{\sigma(i)})\), \(i\in[t]\). Each projection contains
the generating list and is therefore onto \(S\). Compute the least
congruence \(\theta\) on \(S\) satisfying, for both relations,
\[
 (x,y),(x',y')\in R_\sigma\quad\Longrightarrow\quad
           (x\mathrel{\theta}x'\ \Longleftrightarrow\
            y\mathrel{\theta}y').
\]
Starting from equality, close under equivalence, compatibility
and both implications until no pair is added. These rules are
monotone and the full relation satisfies them, so this gives the
least solution. On the quotient the forward implication gives a
well-defined map, and the reverse gives injectivity. Surjectivity
of the projections makes it total and onto, and compatibility
makes it an automorphism. Reject if the two automorphisms have
no common fixed point. The images of the list form a nonempty
invariant set of size at most \(t\), so rejection is sound.
Accept if no choice rejects.

For completeness choose lifts of the actual orbit in a subalgebra
mapping onto \(B\). The restriction to \(S\) need not be onto
\(B\), but each \(R_\sigma\) maps into the graph of the corresponding
automorphism of \(B\). Hence the kernel satisfies both implications and
contains \(\theta\). A common fixed class modulo \(\theta\) would
map to a common fixed point in \(B\), a contradiction. Thus some
choice rejects whenever the interval fails.

Each choice costs polynomial time in \(N\). Each closure uses at
most \(d^2\) passes that add pairs and one final pass, with list
enumeration bounded as in Theorem~\ref{thm:recognition}. Summing
\(d^t(t!)^2\leq d^{3t}\) over \(t\leq\min(m,d)\) gives the claim.
\end{proof}

\paragraph{Cyclic terms and the exponent.}
For fixed \(p\), existence of a cyclic term of arity \(p\) is
decidable in polynomial time \cite[Corollary~14]{KK}. To see the
uniform bound \(d^{O(p)}\) for one binary table on \(d\geq2\) points,
let \(\rho\) be cyclic shift. For every \(x\in D^p\), use the rows
\(\rho^i x\), \(0\leq i<p\), in the column test. A constant vector
gives a term constant on those shifts.

The local terms combine by the regular action \cite[Lemma~13]{KK}.
For idempotent algebras see also \cite[Lemma~2.4]{BKM}.
Starting with a projection \(t\), apply the
test for the next \(x\) to the tuple \((t(\rho^i x))_{0\leq i<p}\).
If \(s\) witnesses success there, the term sending \(y\) to
\(s((t(\rho^i y))_{0\leq i<p})\) is constant on the shifts of \(x\)
because shifting \(x\) cyclically shifts the arguments of \(s\).
On every earlier orbit these arguments were already constant.
The algorithm
need not construct this composite. There are \(d^p\) tuples, at
most \(d^p\) generated vectors per tuple and at most \(d^{2p}\)
pairs per pass. Each successful pass adds a vector, proving the
bound without assuming primality or idempotence.

For a growing prime \(p\), the Exponential Time Hypothesis rules
out time \(f(p)d^{o(p)}\) for any computable \(f\), even for one
commutative idempotent binary operation. In the reduction,
\(d=1+n(k|V|+p-k)\), where \(n\) and \(p=p(k)\) depend only on \(k\).
Since \(k<p(k)<2k\), any \(h(p)=o(p)\) satisfies \(h(p(k))=o(k)\).
Complementing the answer and including the polynomial construction
time would decide clique in time \(g(k)|V|^{o(k)}\) for computable
\(g\), contrary to \cite[Theorem~5.1]{LMS} under that hypothesis.
The same conditional lower bound holds for the interval through
\(p\), matching Corollary~\ref{cor:time} in the order of the exponent.
It also holds for symmetry in arity \(p\) alone, since the reduction
either excludes that arity or gives symmetric terms of every arity.

\appendix
\section{Examples illustrating the proof}\label{sec:examples}

\paragraph{Local updates can stall.}
On \(\{0,1,2\}\) take binary minimum and a symmetric ternary operation
\(s\) returning the singly occurring value on inputs with exactly two
distinct entries, and the minimum otherwise. Consider two alternative
simultaneous updates of a four-tuple \(x\). The first replaces each
\(x_i\) by \(s\) of the other three entries. The second applies \(s\)
to the three values \(\min(x_i,x_j)\) with \(j\ne i\). Both updates
fix \((0,0,1,1)\). In the first,
the omitted value is the minority among the remaining entries. In the
second, a zero sees three zeros and a one sees \((0,0,1)\).
Nevertheless \(\min(\min(x_1,x_2),\min(x_3,x_4))\) is symmetric.
The full table algebra in Section~\ref{sec:tables} allows all terms.

\paragraph{Pairwise intersections do not determine joins.}
On \(\mathbb F_3^2\) use \(b(x,y)=-x-y\) coordinatewise. The kernels
of the three linear forms \(x\), \(y\) and \(x-y\) are congruences,
since the forms commute with \(b\). Each is minimal above equality.
Indeed, identifying distinct points \(u,v\) on a line identifies
\(b(u,u)=u\) with \(b(u,v)\), the third point of that line.
The maps \(z\mapsto b(z,t)\) carry this line bijectively to every
parallel line as \(t\) varies. Thus all classes of the kernel collapse.
Two different kernels meet in equality, yet their join is full, since
lines of different directions meet in exactly one point. Thus each
kernel lies below the join of the other two. A symmetric ternary term
would restrict to one on the line \(\mathbb F_3\times\{0\}\), which
the calculation for \(b(x,y)=-x-y\) in Section~\ref{sec:finite} rules out.

\paragraph{Simplicity alone allows a proper tolerance.}
On \(0<1<2\) put \(b(x,x)=x\) and \(b(x,y)=1\) for \(x\ne y\).
Take the ternary median, modified to return \(1\) whenever both \(0\)
and \(2\) occur. A congruence identifying \(0\) with \(2\) also
identifies \(0\) with \(1\) by \(b\). Identifying \(0\) with \(1\)
forces \(1\) to be identified with \(2\), by fixing the last two
ternary arguments at \(2\). Fixing them at \(0\) gives the converse.
Thus the algebra is simple. Yet \(|x-y|\leq 1\) defines a proper
tolerance above equality. For either operation an endpoint output
requires a strict majority of that endpoint, so opposite endpoint
outputs would require opposite endpoints in some input position.
Every automorphism fixes \(1\), the common value of \(b\) on unequal
inputs. Thus the path tolerance is invariant, a possibility already
excluded for the minimal action by Lemma~\ref{lem:invariant}.

\paragraph{Pairwise lifts need not share a fiber.}
Take a meet on \(\{0,\ldots,6\}\) with bottom \(0\), three incomparable
elements \(1,2,3\) above it, and a chain \(4<5<6\) above all three.
The subset
\[
  P=\{(i,a):i\in\{4,5,6\},\ a\in\{0,1,2,3\},\ a\ne i-3\}
\]
of the square is closed under meet. Unequal second entries give \(0\),
and equal second entries remain allowed at the smaller first entry.
The second projection maps onto \(\{0,1,2,3\}\). Each fiber of the
first projection omits one of \(1,2,3\), so every two outputs lift
together but no fiber covers all four. Fixing the first output at
\(1\) in the triple-lift relation leaves a binary tolerance missing
exactly \((2,3)\) and \((3,2)\). It is precisely this possibility
that Lemma~\ref{lem:all} excludes in Section~\ref{sec:lifts}.

\section*{Declarations}

\paragraph{Supplementary material.}
The \href{https://github.com/zxcipo753/brady-mui-finite-clone-symmetric-operations-cutoff}{repository}
includes a script checking finite examples.
The proof is independent of these computations.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}